\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=0.97in,top=1in,bottom=0.98in,headheight=15pt,headsep=15pt,footskip=28pt]{geometry}
\usepackage{fancyhdr,needspace,xcolor}
\usepackage[unicode,colorlinks=true]{hyperref}
\definecolor{deep}{HTML}{164F59}
\definecolor{muted}{HTML}{495B65}
\hypersetup{linkcolor=deep,citecolor=deep,urlcolor=deep,
pdftitle={One-shot quantum channel simulation at the cost of the hardest output},
pdfauthor={Ryan Werner Bastek},
pdfsubject={Quantum information and entanglement}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\newcommand{\N}{\mathcal N}
\newcommand{\M}{\mathcal M}
\newcommand{\C}{\mathcal C}
\newcommand{\G}{\mathcal G}
\newcommand{\D}{\mathsf D}
\newcommand{\St}{\mathsf S}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\op}[1]{\ket{#1}\bra{#1}}
\newcommand{\vv}[1]{|#1\rangle\!\rangle}
\newcommand{\bb}[1]{\langle\!\langle #1|}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\begin{document}
\raggedbottom\clubpenalty=10000\widowpenalty=10000\displaywidowpenalty=10000
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries One-shot quantum channel simulation\\[3pt]at the cost of the hardest output\par}
\vspace{10pt}
{\large Ryan Werner Bastek\par}
{\small \href{https://orcid.org/0009-0006-1988-7715}{ORCID\enspace 0009-0006-1988-7715}\par}
\vspace{3pt}
{\small January 2, 2027\par}
\end{center}
\begin{abstract}
For a finite quantum channel and a maximally entangled resource of any rank, one device matches the worst of the optimal squared fidelities for preparing each reference-assisted output separately. This attains the upper fidelity bound of Theurer, Fang and Gour at the original error tolerance. A common normalization of projected Kraus operators gives the device. The equality extends to nonzero closed convex cones of positive operators stable under filtering the reference. Among pure resources, exactly those with equal positive Schmidt weights work in every dimension. For fixed input dimension $d\ge2$, shorten the spectrum to the least concentrated $d$-term list majorizing it. Separable simulation matches separate preparation for every channel exactly when this list has at most two values, counting zero. For local operations and classical communication the only outstanding class has two positive values, the larger above $1/(d-1)$.
\end{abstract}

\section{One device and separate preparations}

Alice receives $A$ and Bob must deliver $B$. A third laboratory keeps a reference $R$ that may be entangled with $A$. A simulator must reproduce the action of a channel $\N:A\to B$ on this joint state, without access to $R$.

Consider an easier task. Give Alice and Bob the input description and ask them to prepare the desired output on a replica of $R$ and on $B$. They may use a different protocol for every input. Their approximation may even change the reference marginal. Can one device match their worst-case accuracy?

All spaces are finite dimensional. Put $d=\dim A$, $b=\dim B$ and $R\simeq A$. For a pure input $\psi$ on $RA$ put $\N_\psi=(\id_R\otimes\N)(\psi)$. We identify unit vectors with their projectors. Purification, data processing and Schmidt decomposition justify this input class for channel comparisons. Write $F(\omega,\sigma)=\|\sqrt\omega\sqrt\sigma\|_1$ for root fidelity.

Let $\lambda=(\lambda_1,\ldots,\lambda_r)$ be the decreasing positive squared Schmidt coefficients of a shared pure resource. Allow deterministic local operations and free classical communication (LOCC), without catalysts or quantum communication. Write $\D_\lambda$ for implementable channels and $\St_\lambda$ for preparable states on $R:B$, with the replica at Alice. Define
\begin{equation}\label{eq:scores}
 D_\lambda(\N)=\sup_{\M\in\D_\lambda}\min_\psi F^2(\N_\psi,\M_\psi),
 \qquad S_\lambda(\N)=\min_\psi\sup_{\sigma\in\St_\lambda}F^2(\N_\psi,\sigma).
\end{equation}
Alice can prepare $\psi$ locally before using a simulator, so $D_\lambda\le S_\lambda$. Suprema avoid assuming LOCC is closed. Uniform continuity ensures the minimum in $S_\lambda$ exists. For $\ket{\Phi_m}=m^{-1/2}\sum_{i=1}^m\ket{ii}$ write $D_m,S_m$. The case $m=1$ uses no shared entanglement.

For $0\le\epsilon<1$ let $C_\epsilon(\N)$ be the base-two logarithm of the least rank $m$ with $D_m(\N)\ge1-\epsilon$. Define $C_\epsilon(\omega)$ for a state by the condition $\max_{\sigma\in\St_m}F^2(\omega,\sigma)\ge1-\epsilon$.

\begin{thm}[Common accuracy]\label{thm:main}
For every finite channel $\N$, integer $m\ge1$ and $0\le\epsilon<1$,
\begin{equation}\label{eq:cost}
 D_m(\N)=S_m(\N),\qquad
 C_\epsilon(\N)=\max_\psi C_\epsilon(\N_\psi).
\end{equation}
One-way LOCC attains the optimum. The cost identity holds also in Bell pairs, $\lceil C_\epsilon\rceil$.
\end{thm}

\paragraph{The earlier bounds.}
Theurer, Fang and Gour \cite[Lemma 7 and Theorem 9, Eqs.~(73)--(81)]{tfg} give, in our squared-fidelity convention,
\[
 S_m^2\le D_m\le S_m,\qquad
 \max_\psi C_\epsilon(\N_\psi)\le C_\epsilon(\N)
       \le\max_\psi C_{\epsilon/2}(\N_\psi).
\]
Their cost bounds coincide at zero error. We attain the upper fidelity bound at every rank, hence the lower cost bound at the original tolerance. Their construction \cite[Eqs.~(243)--(246)]{tfg} adds a branch to complete the projected instrument. We instead normalize all projected Kraus operators by the same matrix.

\paragraph{Why minimax alone leaves a question.}
Interchanging the input and channel optimizations is already possible in related settings \cite[Eq.~(76)]{tfg}, \cite[Supplementary Note~1, Lemma~4, Eq.~(45)]{rt}, \cite[Lemma 1, Eq.~(7)]{cjt}. For a fixed input, a channel still preserves the reference marginal. Removing that constraint can strictly improve the score.

For instance, take the qubit identity, $m=1$ and $\ket\psi=\sqrt u\ket{00}+\sqrt{1-u}\ket{11}$ with $u\ge1/2$. A separately prepared product state achieves the optimal separable score $u$, the largest Schmidt weight. For any separable $\sigma$ with $\sigma_R=\psi_R$, a product decomposition gives $\sigma\preceq\psi_R\otimes I$. Thus its score is at most $\tr\psi_R^2=u^2+(1-u)^2$, attained by dephasing. At $u=4/5$ these scores are $0.80$ and $0.68$. Their minima over $u$ both equal $1/2$. See also the optical setting in \cite[End Matter, p.~6, Eq.~(E5) and following paragraph]{ga}.

\paragraph{A different resource constraint.}
Lin, Li and Li \cite[Definition 3.1 and Theorem 4.2, Eqs.~(17)--(21)]{lll} allow arbitrary shared entanglement and limit the alphabet to $M$ forward classical messages. Their pointwise comparison state $\tau$ must obey $\tau\preceq M\rho_R\otimes\sigma$ for some output state $\sigma$, where $\rho_R$ is the input reference marginal. Their pointwise value $G_N(M)$ and protocol value $A_N(M)$ obey $G_N(M)/\mathfrak P_N\le A_N(M)\le G_N(M)$ for a polynomial $\mathfrak P_N$ in the blocklength $N$. Their feasible comparison set depends explicitly on $\rho_R$. Here the shared rank is limited, communication is free, and the same Schmidt number constraint applies at every input. Equation~\eqref{eq:cost} does not remove the polynomial factor in their model.

\section{The normalization argument}\label{sec:main}
A state's Schmidt number is the least $m$ for which it is a mixture of pure states of Schmidt rank at most $m$. These are exactly the states in $\St_m$. Necessity follows by refining local operations into pure branches. Conversely one can sample the branch, prepare it locally and teleport its compressed support.

A channel belongs to $\D_m$ exactly when it admits Kraus matrices of rank at most $m$ \cite[Eq.~(5), theorem and Table I]{namiki}. Indeed, apply the state criterion to its normalized Choi state for necessity. In the other direction write $L_j=U_j C_j$ with $U_j$ an isometry from a space of dimension at most $m$. Alice carries out the instrument with operators $C_j$, teleports the resulting small system and sends $j$. Bob applies $U_j$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We may assume $m\le b$ since teleporting all of $B$ suffices otherwise. Over all finite Kraus families $K_j$ of $\N$ and all rank-$m$ orthogonal projections $P_j$ on $B$, form
\begin{equation}\label{eq:T}
 \G_m=\left\{T=\sum_j K_j^\dagger P_jK_j\right\},\qquad 0\le T\le I .
\end{equation}
This set is compact and convex. Write $\vv K=\sum_a\ket a\otimes K\ket a$ and $J_\N=\sum_j\vv{K_j}\bb{K_j}$. Take the convex hull of pairs $(\vv K\bb K,K^\dagger P K)$ with $\tr K^\dagger K=1$ and $P$ a rank-$m$ projection. Fix the first coordinate to $J_\N/d$, project to the second and multiply by $d$. This gives exactly $\G_m$. If $J_\N$ has rank $n$, all vectors in such a decomposition lie in its support. The pair then has affine dimension at most $n^2-1+d^2$, so $n^2+d^2$ terms suffice by Carath\'eodory's theorem.

\emph{Separate preparation.}
The state formula of \cite[Eq.~(37)]{tfg} takes a convenient form here. For a purification $\ket\psi$ of the input density matrix $\rho$,
\begin{equation}\label{eq:state}
 \max_{\sigma\in\St_m} F^2(\N_\psi,\sigma)
       = \max_{T\in\G_m}\tr(\rho T).
\end{equation}
Purify $\sigma$ by labeling its subnormalized ensemble vectors of Schmidt rank at most $m$. Let $P_j$ contain the $B$ support of vector $j$. Pad both flag spaces with zeros and use Uhlmann's theorem \cite{uhl} to align a purification of $\N_\psi$ with that of $\sigma$. Rotating a Kraus flag implements this alignment, even if $\rho$ is singular. Projecting the $j$th target branch by $P_j$ does not change the overlap. Cauchy--Schwarz bounds its square by the projected norm squared, $\tr(\rho T)$. Conversely, normalize the projected vector when nonzero. It purifies an allowed state and has the required overlap. A zero norm gives a trivial lower bound.

\emph{One device.}
Bilinear minimax \cite{sion} gives
\begin{equation}\label{eq:minimax}
 t=S_m(\N)=\min_\rho\max_{T\in\G_m}\tr(\rho T)
      =\max_{T\in\G_m}\lambda_{\min}(T)\ \ge m/b .
\end{equation}
Averaging the coordinate projections onto all $m$-subsets gives $(m/b)I\in\G_m$, so an optimizer is invertible. Take an optimizer and define
\begin{equation}\label{eq:normal}
 L_j=P_jK_jT^{-1/2},\qquad
 \sum_j L_j^\dagger L_j=I,\qquad \sum_j K_j^\dagger L_j=\sqrt T.
\end{equation}
Each $L_j$ has rank at most $m$. Using the same flags for both purifications gives overlap $\tr(\rho\sqrt T)\ge\sqrt t$ for \emph{every} input. The inverse square root is part of the complete instrument, so no postselection is required. Thus $D_m\ge t$, proving equality.

The state sets are nested in $m$ and rank $d$ suffices for every input. Thus the least successful channel rank is the largest of the individual least ranks, which gives \eqref{eq:cost}. Rounding the logarithms up gives the Bell-pair statement.
\end{proof}

At a saddle point $(\rho_*,T_*)$ in \eqref{eq:minimax}, $(T_*-tI)\rho_*=0$ by positivity. The hard input therefore lives in the least-eigenvalue space of the normalizer. The simulator and that input are simultaneous optimality certificates.

\paragraph{Why the normalization need not be scalar.}
Take $K_1=\diag(1,1,0)$ and $K_2=\diag(0,0,1)$, with $m=1$. Split $K_1$ into two equal Kraus copies and retain a different coordinate in each. Keep $K_2$ unchanged. Then $T=\diag(1/2,1/2,1)$, and \eqref{eq:normal} gives complete dephasing. A Bell input on the first two coordinates certifies $t=1/2$.

\subsection{Why the error tolerance matters}\label{sec:erasure}
Let $\mathcal E_s$ transmit a $d$-level input with probability $s$ and otherwise replace it by an orthogonal erasure flag. Treat $n$ parallel uses as one channel, allowing a joint simulator and a joint reference. If $K\sim\operatorname{Binomial}(n,s)$ counts the transmitted systems, then
\begin{equation}\label{eq:erasures}
 D_m(\mathcal E_s^{\otimes n})=\mathbb E\min\{1,m/d^K\}.
\end{equation}

Dephase the flag of a comparison state. The target is unchanged, the Schmidt number cannot increase and the fidelity cannot decrease. For a pattern $f$ of probability $w_f$, let $s_f$ be the best conditional squared fidelity. Maximizing the root fidelity $\sum_f\sqrt{w_f u_f s_f}$ over comparison probabilities $u_f$ gives $\sqrt{\sum_f w_f s_f}$ by Cauchy--Schwarz. The conditional comparisons may be chosen independently because the flags are local to Bob.

With $k$ transmitted systems, the conditional state lives on a Bob space of dimension $d^k$. Its separate score is at least $\min(1,m/d^k)$ by averaging rank-$m$ projections on that space when $m<d^k$. Apply the projections to a purification and normalize as in \eqref{eq:state}. A product of $n$ maximally entangled inputs attains this lower bound in every pattern. Indeed, discarding the reference halves of the erased pairs leaves a maximally entangled state of rank $d^k$, whose best squared overlap with a Schmidt number $m$ state is at most $m/d^k$. Theorem~\ref{thm:main} proves \eqref{eq:erasures}.

For one use with $s=1/2$ and $d=12$, the required ranks at errors $1/5$ and $1/10$ are eight and ten, or three and four Bell pairs. For $100$ qubit uses with $s=1/2$, the exact cost at $1/5$ is $53$ Bell pairs. The earlier upper bound uses the state threshold at $1/10$ and gives $56$.

\paragraph{The difference grows with blocklength.}
For fixed $0<s,\epsilon<1$ and $d\ge2$, let $\Phi$ be the standard normal distribution function. Then
\begin{equation}\label{eq:normalapprox}
 C_\epsilon(\mathcal E_s^{\otimes n})
 =\big[ns+\sqrt{ns(1-s)}\,\Phi^{-1}(1-\epsilon)\big]\log_2 d+O(1).
\end{equation}
Indeed, for $y=\log_d m$ the difference between \eqref{eq:erasures} and $\Pr(K\le y)$ lies between zero and $\max_k\Pr(K=k)/(1-1/d)$ by a geometric sum. This is $O(n^{-1/2})$ by Stirling's formula. The Berry--Esseen theorem gives the same uniform error for the normal approximation to the distribution function. The normal density is positive at the stated quantile, so shifting $y$ a sufficiently large constant to either side brackets the threshold. Rounding $m$ up changes $y$ by at most a constant. Hence replacing $\epsilon$ by $\epsilon/2$ in the state threshold increases this cost estimate by order $\sqrt n$.

\section{A general result for reference filters}\label{sec:cone}
Let $\C$ be a nonzero closed convex cone of positive semidefinite operators on $R\otimes B$. Suppose that for all matrices $H$ on $R$,
\begin{equation}\label{eq:filters}
 X\in\C\quad\Longrightarrow\quad (H\otimes I)X(H^\dagger\otimes I)\in\C .
\end{equation}
Admit comparison states in the trace-one slice of $\C$ and channels with Choi operator in $\C$. The latter set is nonempty by twirling the reference of a nonzero member and rescaling.

\begin{thm}[Reference filters]\label{thm:cone}
With these two sets the scores in \eqref{eq:scores} agree. Their common value is the largest $t$ satisfying
\begin{equation}\label{eq:program}
 \begin{pmatrix}J_\N&Z\\ Z^\dagger&X\end{pmatrix}\succeq0,\quad
 X\in\C,\quad \tr_B Z=\tr_B X=T^{\mathsf T},\quad T\succeq tI .
\end{equation}
The transpose uses the Choi basis. This is a semidefinite program whenever the cone has a semidefinite representation.
\end{thm}

\begin{proof}
Write $\ket\Omega=\sum_a\ket{aa}$ without normalization. A pure input has the form $\ket\psi=(H\otimes I)\ket\Omega$ with reduced input state $\rho=(H^\dagger H)^{\mathsf T}$. Applying any admissible channel to $\psi$ gives a reference filter of its Choi operator. This proves $D_{\C}\le S_{\C}$ in the notation of \eqref{eq:scores}.

Factor the positive block in \eqref{eq:program} into columns $\binom{\vv{K_j}}{\vv{L_j}}$ and stack the two families into maps $V,W:A\to B\otimes E$ with a common flag space $E$. In this convention $\tr_B Z=(W^\dagger V)^{\mathsf T}$ and $\tr_B X=(W^\dagger W)^{\mathsf T}$. Consequently
\[
 V^\dagger V=I,\qquad W^\dagger V=V^\dagger W=W^\dagger W=T .
\]
Thus $I-T=(V-W)^\dagger(V-W)\succeq0$. The attainable $T$ form a compact convex set $\G_{\C}$, since the positive block has trace at most $2d$ and the constraints are closed and convex. Taking $X=Z=0$ is feasible for $t=0$.

We claim that the best separate squared fidelity at $\psi$ is $\max_{T\in\G_{\C}}\tr(\rho T)$. In one direction $(I\otimes W)\ket\psi$, if nonzero, normalizes to a purification of an admissible comparison. Its unnormalized state on $RB$ is a reference filter of $X$. Its squared overlap with $(I\otimes V)\ket\psi$ after normalization is $\tr(\rho T)$. The zero vector gives the trivial bound.

For the reverse direction fix an admissible comparison $\sigma$ and align its purification $\ket\eta$ with $(I\otimes V)\ket\psi$ by Uhlmann's theorem, enlarging $E$ if necessary. Define a map $W:A\to B\otimes E$ by
\[
 (I\otimes W)\ket\Omega=(H^+\otimes I_{BE})\ket\eta ,
\]
where $+$ denotes the Moore--Penrose inverse. Its Choi operator after tracing $E$ belongs to $\C$ by \eqref{eq:filters}. Even when $H$ is singular, $(I\otimes W)\ket\psi=(HH^+\otimes I_{BE})\ket\eta$ has norm at most one and retains the full overlap, since the target is supported on $\operatorname{ran} H$ on the reference.

Let $P=WW^+$ project onto the range of $W$ in $B\otimes E$. Orthogonal projection and Cauchy--Schwarz give
\[
 F^2(\N_\psi,\sigma)\le\|(I\otimes PV)\ket\psi\|^2=\tr(\rho V^\dagger PV).
\]
Replace $W$ by $W'=PV=W(W^+V)$. Right multiplication filters the Choi reference by the transpose, so the new lower block remains in $\C$. The pair $V,W'$ produces a feasible block with $W'^\dagger W'=W'^\dagger V=V^\dagger PV$. This proves the claim.

Bilinear minimax now yields $S_{\C}=\max_{T\in\G_{\C}}\lambda_{\min}(T)$. At a positive optimum the isometry $WT^{-1/2}$ from an optimizing block is admissible by \eqref{eq:filters} and has overlap operator $\sqrt T$. At a zero optimum the upper bound suffices.
\end{proof}

\paragraph{The special case and the program.}
The cone generated by projectors onto vectors of Schmidt rank at most $m$ is closed by compactness of its trace-one slice, convex by construction and stable under reference filters. Its states and channels are precisely $\St_m$ and $\D_m$. Thus the equality in Theorem~\ref{thm:main} follows from Theorem~\ref{thm:cone}. The direct proof additionally gives the Kraus construction.

The device value alone already follows from Katariya and Wilde \cite[Proposition 55, Eq.~(7.35)]{kw}. In their root-fidelity program one can vary the second Choi matrix $Y$ over $Y\in\C$, $\tr_B Y=I$. Lin, Li and Li \cite[Theorem 6.2, Eqs.~(85)--(86)]{lll} likewise optimize a variable channel in a specified protocol class. In \eqref{eq:program} the lower block $X$ can be subnormalized as a map. The aligned partial traces connect the device value to the larger comparison set of states with arbitrary reference marginal. The polar normalization itself has a precedent in Bures projection \cite[Proposition 23(3)]{at}.

\paragraph{Two applications.}
Positivity under partial transpose gives a cone with a semidefinite description, since reference filtering commutes with transposition on $B$. Another example is the cone of operators with a permutation-invariant extension to $R B_1\cdots B_k$ having marginal $X$ on $R B_1$. The trace bound on extensions gives closedness, and filtering $R$ preserves the extension. An extension of a channel's Choi operator is itself the Choi operator of a channel to all $k$ receivers. Hence if each desired output is within squared infidelity $\epsilon$ of some $k$-extendible state, one symmetric broadcast channel attains that tolerance on each receiver for every input. For divergence $-\log F^2$ the $k$-unextendible channel divergence of \cite[Definition 7, Eq.~(35)]{kdww} is the negative logarithm of the value in \eqref{eq:program}.

\section{Which pure resources work in all dimensions?}\label{sec:failure}
A shared pure resource constrains the entire list of Schmidt weights. For a separate preparation one may choose a fresh ensemble at each input. A simulator must respect the constraints from all prefixes in a single decomposition. Write $\lambda\prec\nu$ if every decreasing prefix sum of $\lambda$ is at most that of $\nu$, padding by zeros and with equal total mass.

\begin{lem}[Preparing an ensemble]\label{lem:ensemble}
Suppose an output has a pure ensemble with probabilities $q_f$ and decreasing Schmidt weights $\mu^{(f)}$. If $\lambda\prec\sum_f q_f\mu^{(f)}$, the output belongs to $\St_\lambda$.
\end{lem}
\begin{proof}
This is the sufficient direction of the ensemble conversion criterion \cite[Theorem 1]{jp}. Use Nielsen's theorem \cite[Theorem 1]{nielsen} to convert to the average list $v=\sum_f q_f\mu^{(f)}$. Alice applies a diagonal instrument with entries $\sqrt{q_f\mu_j^{(f)}/v_j}$ on the support of $v$. Its squared entries sum to one at each supported $j$. After communicating $f$ the parties rotate to the prescribed Schmidt bases.
\end{proof}

\begin{lem}[Simultaneous rank constraints]\label{lem:split}
Even a separable trace-preserving operation using the given pure resource has an effective Kraus family $M_\ell=\sum_{j=1}^r M_{\ell j}$ satisfying
\begin{equation}\label{eq:sep}
 \rank M_{\ell j}\le1,\qquad
 \sum_\ell M_{\ell i}^\dagger M_{\ell j}=\delta_{ij}\lambda_j I .
\end{equation}
If the target uses orthogonal output flags $f$ with a single Kraus matrix $K_f$ per flag, exact simulation after dephasing the flags requires
\begin{equation}\label{eq:flags}
 M_\ell=c_\ell K_{f(\ell)},\qquad \sum_{\ell:f(\ell)=f}|c_\ell|^2=1
\end{equation}
for nonzero target blocks.
\end{lem}
\begin{proof}
The separable operation is trace preserving on the full $AA_0:B_0$ space, with $A_0,B_0$ the resource registers. Resolve Alice's discarded outputs into bras and write product Kraus operators as $\bra{\alpha_\ell}_{AA_0}\otimes B_\ell$ where $B_\ell:B_0\to B$. Contract with $\sqrt{\lambda_j}\ket{jj}_{A_0B_0}$ to get $M_{\ell j}$ of rank at most one. Matrix elements of trace preservation between $\ket{ii}$ and $\ket{jj}$ give \eqref{eq:sep}. For a flagged output, refine each $B_\ell$ by the flag projectors before contracting with the resource. Every component $M_{\ell j}$ then lands in the same flag $f(\ell)$ for that $\ell$. Each nonzero target flag block has a rank-one Choi matrix, proving \eqref{eq:flags}.
\end{proof}

For a prefix of size $h$ put $U_\ell=\sum_{j\le h}M_{\ell j}$, $W_\ell=M_\ell-U_\ell$ and $\tau=\sum_{j>h}\lambda_j$. Then
\begin{equation}\label{eq:budgets}
 \sum_\ell U_\ell^\dagger U_\ell=(1-\tau)I,\qquad
 \sum_\ell W_\ell^\dagger W_\ell=\tau I,\qquad
 \sum_\ell U_\ell^\dagger W_\ell=0 .
\end{equation}
The \emph{same} refinement satisfies these relations for every prefix.

\begin{thm}[Pure resources in all dimensions]\label{thm:iff}
The equality $D_\lambda(\N)=S_\lambda(\N)$ holds for all finite channels if and only if all positive Schmidt weights are equal. For each nonuniform list of length $r$ there is a channel with $d=r+1$, $b=2r^2$ and $S_\lambda=1>D_\lambda$. The strict inequality persists for separable simulation.
\end{thm}
\begin{proof}
Theorem~\ref{thm:main} gives sufficiency. The counterexample will force an exact simulator to devote all its available rank to prescribed output subspaces on an $r$-dimensional input plane. On the remaining input direction, the tail components would then have nowhere to put their required weight.

\emph{The channel.} Choose a strict drop $\lambda_h>\lambda_{h+1}$ and use $\tau$ as above. Split the input into $\ket0$ and the $r$-plane with projector $\Pi=\sum_{j=1}^r\op j$. For $u=0,\ldots,r-1$ use the cyclic shifts $\pi_u(j)=1+((j-1+u)\bmod r)$. Each flag $f=(u,z)$ with $z=\pm1$ has its own $r$-dimensional output block. Let
\begin{equation}\label{eq:extra}
 K_f=\frac{z}{\sqrt{2r}}\ket{f,1}\bra0+
        \sum_{j=1}^r \sqrt{\lambda_j/2}\ket{f,j}\bra{\pi_u(j)} .
\end{equation}
The signs cancel the cross terms and the shifts give $\sum_f K_f^\dagger K_f=I$.

\emph{Preparing a specified output.} For input marginal $\rho$, the unnormalized branch vectors have output reductions $K_f\rho K_f^\dagger$. Their traces $q_f=\tr(K_f\rho K_f^\dagger)$ are the ensemble probabilities, and zero-probability terms are omitted. The sum of their largest $k$ eigenvalues, summed over flags, is at least the mass in the first $k$ rows in each flag. For $1\le k\le r$ this mass is
\[
 \rho_{00}+\tr(\Pi\rho)\sum_{j\le k}\lambda_j\ \ge\ \sum_{j\le k}\lambda_j .
\]
Thus Lemma~\ref{lem:ensemble} prepares every output separately.

\emph{The rank constraint on the plane.} Suppose a separable simulator were exact. Refine its output flags as in Lemma~\ref{lem:split}. Every matrix in the resulting decomposition must obey \eqref{eq:flags}. On the plane the singular values of $M_\ell\Pi$ are $|c_\ell|\sqrt{\lambda_j/2}$. The Eckart--Young theorem for best rank-$h$ approximation in Frobenius norm gives
\[
 r\tau=\sum_\ell\|W_\ell\Pi\|_F^2
 =\sum_\ell\|M_\ell\Pi-U_\ell\Pi\|_F^2
 \ge\sum_\ell |c_\ell|^2\tau/2=r\tau .
\]
The left endpoint is fixed by the resource through \eqref{eq:budgets}. The right endpoint is fixed by the target, since each of the $2r$ flags contributes $\tau/2$. No individual error can be smaller than its best rank-$h$ error. Thus equality holds separately in every branch.

\emph{The extra input direction.} For $c_\ell\ne0$, the strict gap between singular values $h$ and $h+1$ makes the best rank-$h$ approximation unique. It fixes $U_\ell\Pi$ to the first $h$ rows and $W_\ell\Pi$ to the last $r-h$ rows. These images already have dimensions $h$ and $r-h$. The rank bounds leave no room to enlarge either image on $\ket0$.

Now $M_\ell\ket0$ lies in the first row. Only $U_\ell$ can supply it, so $W_\ell\ket0=0$. If $c_\ell=0$, then $M_\ell\ket0=0$ even though $W_\ell\ket0$ might be nonzero. Each branch therefore contributes zero to the sum below. By \eqref{eq:budgets},
\[
 \sum_\ell \ip{W_\ell\ket0}{M_\ell\ket0}=\tau>0.
\]
This contradiction excludes exact separable simulation. The separable trace-preserving operations on the fixed spaces form a compact set by the closed separable Choi cone and the trace constraint. Equality of channels follows from equality on a maximally entangled input. Hence even the supremum over LOCC is strictly below one.
\end{proof}

\needspace{11\baselineskip}
\subsection{One input that witnesses the error}
The strict separation above can be quantified using the same channel. Even the input that detects the error can be chosen independently of the weights at a given rank.

\begin{prop}[Error bound for every nonuniform spectrum]\label{prop:gap}
Let $r\ge2$. For the channel \eqref{eq:extra}, let $\psi_x$ purify the input marginal
\[
 \rho_x=x\Pi/r+(1-x)\op0 .
\]
For every separable simulator $\M$ using the resource $\lambda$,
\begin{equation}\label{eq:floor}
 1-F^2(\N_{\psi_{4/5}},\M_{\psi_{4/5}})
 \ \ge\ \frac18\max_{1\le h<r}\tau_h
 \left(\frac{\lambda_r(\lambda_1-\lambda_{h+1})}
 {\lambda_r+\lambda_1-\lambda_{h+1}}\right)^2,\qquad
 \tau_h=\sum_{j>h}\lambda_j .
\end{equation}
For $\lambda=(2/3,1/3)$ the bound is $1/864$. With $x=4417/5182$ the bound improves to $137/46638$ for this spectrum.
\end{prop}

The first bound is positive as soon as the largest and smallest weights differ, by taking $h=r-1$. The proof in Appendix~\ref{app:gap} estimates how much of the first output row the tail operators must occupy to simulate $\ket0$, and how much that costs on the $r$-plane. Neither constant is claimed to be optimal.

\section{A classification at fixed input dimension}\label{sec:fixed}
For a fixed $d\ge2$ write $\lambda_j=0$ for $j>r$. Choose the largest $c\in[0,1/d]$ satisfying
\[
 \sum_{i=1}^d\max(\lambda_i,c)=1,\qquad
 \nu_i=\max(\lambda_i,c)\quad (1\le i\le d).
\]
The sum varies continuously from at most one to at least one. All choices solving the equation give the same list $\nu$. If $\lambda_1\le1/d$ the list is uniform and teleportation solves every instance. We have $\lambda\prec\nu$, and every strict drop of $\nu$ occurs at an unchanged prefix of $\lambda$. The list is the least concentrated decreasing $d$-term list majorizing $\lambda$, since the prefix sums of any such list are concave and lie above the chord from the last unchanged prefix to $(d,1)$. When no entry is unchanged, start the chord at $(0,0)$.

Fang \cite[Theorem 1]{fang} proves the exact qubit-to-qubit result. For arbitrary finite outputs we credit the qubit-input criterion to Mergen's public abstract \cite{mergen}. The argument below is self-contained. Kondra, Datta and Streltsov \cite[p.~8, Theorem~4 and Eq.~(45)]{kds} give the related two-qubit state conversion formula. Their Eq.~(45) gives the maximal fidelity at a specified success probability. The deterministic case sets that probability to one.

\begin{thm}[Fixed dimension]\label{thm:dim}
Fix $d\ge2$. If $\nu$ is uniform, or uniform on its support with a zero tail, then $D_\lambda=S_\lambda$ for every channel. If $\nu$ has at least three distinct entries, counting zero, then some channel has $S_\lambda=1>D_\lambda$ even for separable simulation.

For the remaining case let $\nu$ have $h$ copies of $p$ and $d-h$ copies of $q$ with $p>q>0$. Put $a=hp$ and $t=S_h(\N)$, with the subscript $h$ denoting a maximally entangled resource. Whenever $\min(t,a)\le h/(d-1)$, in particular for every channel if $p\le1/(d-1)$, we have

\begin{equation}\label{eq:curve}
 D_\lambda(\N)=S_\lambda(\N)=
 \begin{cases}
 1,&t\ge a,\\
 (\sqrt{at}+\sqrt{(1-a)(1-t)})^2,&t<a .
 \end{cases}
\end{equation}
The upper bound on $S_\lambda$ given by the right side holds for all $p>q>0$.

\end{thm}

\subsection{Balancing one prefix}
\begin{proof}[Proof of the positive direction]
The uniform list is covered by teleportation. If $\nu$ ends in zeros then $\lambda=\nu$ up to padding, so the case uniform on its support follows from Theorem~\ref{thm:main}. Assume $p>q>0$.

Pad $B$ isometrically to dimension at least $d$ if needed. This does not affect $S_h$, since a local channel can retract the added directions onto the original space and fidelity is monotone. The protocol below can also be followed by this retraction.

Use the compact convex set of sums $H=\sum_jK_j^\dagger P_jK_j$ with $P_j$ now a rank-$h$ projection in a $d$-plane containing the range of $K_j$. The compactness argument for \eqref{eq:T} includes this plane as a variable. The support function in positive directions remains unchanged, since the top $h$ eigenspaces of $K_j\rho K_j^\dagger$ can be chosen within the plane. Put $v=\min(t,a)$. The argument uses only $v\le h/(d-1)$, which follows from $v\le a$ under the spectral hypothesis. We claim that $vI$ belongs to the set.

It suffices to show $\max_H\tr(XH)\ge v\tr X$ for every Hermitian $X$. For $X\succeq0$ this is \eqref{eq:minimax} after scaling. For negative trace use $H=(h/d)I$, obtained by averaging within each plane, and $v\ge h/d$ (averaging gives $t\ge h/d$, and $p\ge1/d$). Otherwise, if $X$ is indefinite with nonnegative trace, each $K_jXK_j^\dagger$ has at most $d-1$ positive eigenvalues. The sum of the largest $h$ eigenvalues on the plane is at least $h/(d-1)$ times the trace, by dropping the smallest nonpositive eigenvalue and averaging the rest. Summing proves the claim because $v\le h/(d-1)$.

Choose bases of the planes with the first $h$ vectors spanning $P_j$. Write $K_j=\sum_{i=1}^d\ket{u_{ji}}\bra{z_{ji}}$. Use $L=\operatorname{lcm}(h,d-h)$ copies of each Kraus matrix, scaled by $1/\sqrt L$. In copy $l=0,\ldots,L-1$ cyclically rotate the paired rows and basis vectors by $l$ places within each group. Each position then receives its group average. Relabel the copies by $j$. Now
\[
 \sum_j\op{z_{ji}}=\gamma_i I,\qquad
 \gamma_i=
 \begin{cases}
 v/h & i\le h,\\
 (1-v)/(d-h)&i>h .
 \end{cases}
\]
For the pure resource with weights $\gamma$, Alice measures with bras
\[
 \frac1{\sqrt d}\sum_i e^{2\pi\mathrm i ki/d}
       \frac{\bra{z_{ji}}\otimes\bra i}{\sqrt{\gamma_i}},
 \qquad k=0,\ldots,d-1 .
\]
Fourier orthogonality and the row sums prove completeness. Bob maps $\ket i$ to $e^{-2\pi\mathrm i ki/d}\ket{u_{ji}}$, producing the effective matrix $K_j/\sqrt d$. Thus $\gamma$ implements the target exactly.

The actual resource converts to $\nu$ by majorization. If $v=a$ this is $\gamma$. Otherwise running the same protocol with $\nu$ gives root fidelity at least the resource overlap $\sqrt{at}+\sqrt{(1-a)(1-t)}$ for every input.

\emph{The upper bound for every two-level list.}
For $t\ge a$ the bound is one. Otherwise choose a minimizing input for $S_h=t$, and denote its target output by $\omega$. The Bures angle $\theta(\xi,\zeta)=\arccos F(\xi,\zeta)$ is contractive and satisfies the triangle inequality by the purification formula. The minimum angle from $\omega$ to $\St_h$ is $\arccos\sqrt t$.

Run any separate preparation twice. In the first run use the original resource, obtaining $\sigma$. In the second use its normalized Schmidt truncation through $h$, obtaining $\sigma'\in\St_h$. The strict drop preserves the original prefix mass $a$. Therefore
\[
 \arccos\sqrt t\le\theta(\omega,\sigma')
 \le\theta(\omega,\sigma)+\theta(\sigma,\sigma')
 \le\theta(\omega,\sigma)+\arccos\sqrt a .
\]
The difference of the two inverse cosines is positive. Taking its squared cosine gives exactly the second line of \eqref{eq:curve}.

\end{proof}

For $d=2$ the bound on $p$ is automatic. With $a=\max(1/2,\lambda_1)$, the exact threshold is $a\le S_1$, as in \cite{mergen}. \par For $d=3$, the list $(9/20,11/40,11/40)$ works for every channel by the positive direction. Changing the last two entries to $7/20,1/5$ while keeping the largest weight fixed leads to a different answer.

\subsection{Two incompatible truncations}
\begin{proof}[Proof of the negative direction]
When $\nu_d=0$ and there are at least three distinct entries, $r<d$ and the positive weights are nonuniform. Use Theorem~\ref{thm:iff} on $r+1$ dimensions and precede the channel by a compression that keeps this subspace unchanged and replaces its orthogonal complement by $\op0$. Every resulting input to the smaller channel is a mixture of pure states, each with reference support of dimension at most $r+1$, so all outputs remain preparable. Restricting any simulator to the subspace would contradict the theorem.

\emph{Choosing incompatible row sets.} Suppose $\nu_d>0$. Choose strict drops at $h<k<d$. Use $S_l=\{1,\ldots,l\}$ for $0\le l\le d$, except that $S_k=\{2,\ldots,k+1\}$. Thus $S_h\not\subset S_k$. Write $P_S$ for the corresponding diagonal projection. For small $\eta>0$ let
\[
 w_{ij}=\nu_j-\eta\big({\bf 1}_{i\in S_j}-{\bf 1}_{i\in S_{j-1}}\big).
\]
Choose $0<\eta<\min\{\nu_d,(\nu_h-\nu_{h+1})/2,(\nu_k-\nu_{k+1})/2\}$. All entries are positive and the two gaps persist between all entries on opposite sides of either cut. Use $d+1$ orthogonal output flags, each with $d$ rows. Suppressing the embeddings, take
\begin{equation}\label{eq:nested}
 K_*=\sqrt\eta\, I,\qquad K_\pi=\diag_i\sqrt{w_{i,\pi(i)}} ,
\end{equation}
where $\pi$ runs through the $d$ cyclic shifts. Trace preservation follows from $\sum_j w_{ij}=1-\eta$ for every $i$.

\emph{One ensemble for each input.} For any $l$ select rows $S_l$ in the special flag and rows $\{i:\pi(i)\le l\}$ in flag $\pi$. The sum of the resulting pulled-back projections is
\[
 \eta P_{S_l}+\diag_i\sum_{j\le l}w_{ij}
       =\left(\sum_{j\le l}\nu_j\right) I .
\]
On every input these selected rows give a lower bound on the average top-$l$ Schmidt weight. Since $\lambda\prec\nu$, Lemma~\ref{lem:ensemble} applies. For this argument the selected sets need not be nested.

\emph{Forcing equality at two cuts.} For $l=h,k$ take $\rho_l$ proportional to $I+\delta P_{S_l}$ with
\[
 0<\delta<\min_{l\in\{h,k\}}\left(\frac{\nu_l-\eta}{\nu_{l+1}+\eta}-1\right).
\]
The selected rows are now the unique top-$l$ left singular subspace of $K_f\sqrt{\rho_l}$ in every flag. This follows from the strict gaps for the shifts and from $\delta>0$ for the special flag. The average top-$l$ weight equals $\sum_{j\le l}\lambda_j$.

In an exact separable simulation let $U_{\ell,l}=\sum_{j\le l}M_{\ell j}$. Then
\[
 \sum_\ell\|(M_\ell-U_{\ell,l})\sqrt{\rho_l}\|_F^2
       =1-\sum_{j\le l}\lambda_j .
\]
By \eqref{eq:flags}, the list of squared singular values in each branch is the target list multiplied by $|c_\ell|^2$. Summing the discarded weights over all branches therefore gives precisely the right side. The left side is a sum of errors of particular rank-$l$ approximations. Each error must attain its own minimum.

\emph{The contradiction.} Fix one special branch with $c_\ell\ne0$. The decomposition $M_{\ell j}$ belongs to the physical operation, so it must be the same at both probes. Uniqueness of the two best approximations, followed by right multiplication by $\rho_l^{-1/2}$, forces
\[
 U_{\ell,h}=c_\ell\sqrt\eta\, P_{S_h},\qquad
 U_{\ell,k}=c_\ell\sqrt\eta\, P_{S_k}.
\]
The difference has rank $|S_h\mathbin{\triangle}S_k|=k-h+2$. But it is a sum of $k-h$ matrices of rank at most one by \eqref{eq:sep}. This contradiction rules out exact simulation. Compactness of the separable trace-preserving operations, as in Theorem~\ref{thm:iff}, gives a strict fidelity gap.
\end{proof}

The two inputs in this proof impose different requirements on the same physical branches. For $\lambda=(9/20,7/20,1/5)$ take $S_1=\{1\}$, $S_2=\{2,3\}$, $\eta=1/100$ and $\delta=1/20$. The difference forced on the special branch has rank three, although only one Schmidt term was added. In particular, the qubit equality can fail at the very next input dimension even for a resource of full rank.

\section{Two distinct weights under separable operations}\label{sec:sep}
Write $D_\lambda^{\rm sep}$ for the device score with separable trace-preserving operations on the input and resource. We have
\[
 D_\lambda\le D_\lambda^{\rm sep}\le S_\lambda .
\]
For the second inequality, Alice can prepare the test input locally. A separable operation on the resulting pure state gives a pure ensemble attainable by LOCC \cite[Theorem 1]{gg}. One may discard the branch labels to recover the simulated output.

For mixed inputs the distinction between the two classes already arises in state conversion. Chitambar and Duan \cite[Theorem~2]{cd} exhibit a mixed state of two qutrits that a separable operation converts deterministically to a pure entangled state, whereas LOCC cannot. Here the resource is pure and the same device must act on every input.

\begin{thm}[Fixed dimension for separable operations]\label{thm:sep}
For fixed $d\ge2$, the identity $D_\lambda^{\rm sep}=S_\lambda$ holds for every channel with input dimension $d$ if and only if the shortened list $\nu$ has at most two distinct entries, counting zero. For two positive levels the common value is given by \eqref{eq:curve} without the restriction on $p$.
\end{thm}

\begin{proof}
The negative direction is the two-cut obstruction in Theorem~\ref{thm:dim}. A constant list permits teleportation, and a list with one positive level and zeros corresponds to a maximally entangled resource. For $p>q>0$ keep the notation $k=d-h$, $a=hp$, $t=S_h(\N)$. We pad the output to dimension at least $d$ and retract at the end if needed. We show how to implement $\N$ exactly from
\[
 \gamma=(\underbrace{t/h,\ldots,t/h}_{h},
          \underbrace{(1-t)/k,\ldots,(1-t)/k}_{k}).
\]
Here $t\ge h/d$ by averaging in the output planes of Section~\ref{sec:fixed}. If $t=1$, Theorem~\ref{thm:main} suffices. Suppose $t<1$.

\emph{A common subspace.}
Take a saddle point $(\rho,H)$ in \eqref{eq:minimax} for rank $h$, with $H=\sum_j K_j^\dagger P_jK_j$. Write $E=\operatorname{ran}\rho$ and $e=\dim E$. We have $H\succeq tI$ and $H|_E=tI_E$. Also $e>h$, since a pure input with Schmidt rank at most $h$ already has an output of Schmidt number at most $h$. Each projection $P_j$ maximizes $\tr(P_jK_j\rho K_j^\dagger)$ separately. It therefore captures at least $\min\{h,\rank(K_j|_E)\}$ independent directions in $K_jE$, giving
\[
 \rank\big((I-P_j)K_j|_E\big)\le e-h .
\]

\emph{Balancing the two groups of rows.}
With equal probabilities choose one of
\[
 L_\pm=tH^{-1}\ \pm\ \big(tH^{-1}-t^2H^{-2}\big)^{1/2}.
\]
The radicand is positive semidefinite and both matrices fix $E$. Their mean is $tH^{-1}$ and $\mathbb E L^\dagger H L=tI$. Set $U_j=P_jK_j L$ and $W_j=K_j-U_j$. The rank of $U_j$ is at most $h$. On $E$ the preceding rank estimate applies to $W_j$. Extending its domain can add at most $d-e$ to its rank, so $\rank W_j\le k$.

Include the sign in the index $j$ and absorb $1/\sqrt2$ into all three matrices. The mean and second moment just computed give $\sum_j U_j^\dagger K_j=\sum_j U_j^\dagger U_j=tI$. Consequently
\begin{equation}\label{eq:two}
 \sum_j U_j^\dagger U_j=tI,\qquad
 \sum_j W_j^\dagger W_j=(1-t)I,\qquad
 \sum_j U_j^\dagger W_j=0 .
\end{equation}

\emph{Completing the operation on all inputs.}
For each $j$ write $K_j=\sum_{i=1}^d\ket{b_i}\bra{a_i}$, suppressing $j$ on the vectors. Choose the first $h$ terms to give $U_j$ and the last $k$ to give $W_j$. Within each group the $b_i$ are orthonormal. The two groups can overlap. This freedom permits \eqref{eq:two} even if a common orthogonal choice of rows is unavailable.

Use a product Kraus operator with Alice's bra $\sum_i\bra{a_i}\otimes\bra i/\sqrt{\gamma_i}$ and Bob's matrix $\sum_i\ket{b_i}\bra i$. Contracting with the resource gives $K_j$. Uniformly permute the paired terms within each group, and multiply $\bra{a_i}$ and $\ket{b_i}$ by opposite phases $z_i,\bar z_i$, with $z_i$ independent uniform cube roots of unity. Include all choices as Kraus labels, weighted by square roots of probabilities. These changes preserve the effective channel.

To verify trace preservation on the full input, the block of the summed effects between resource indices $(i,m)$ and $(j',n)$ carries the phase $\bar z_i z_{j'}z_m\bar z_n$. Only two cases survive.
\begin{itemize}
\item If $i=j'$ and $m=n$, then $\|b_m\|=1$. Averaging the row at $i$ gives $\sum_j U_j^\dagger U_j/(h\gamma_1)=I$ in the first group, or $\sum_j W_j^\dagger W_j/(k\gamma_d)=I$ in the second.
\item If $i=m$ and $j'=n$ with $i\ne j'$, the entry vanishes by orthogonality within a group. For different groups it is $\sum_j U_j^\dagger W_j/(hk\sqrt{\gamma_1\gamma_d})$ or its adjoint, also zero.
\end{itemize}
Thus the operation is separable and trace preserving. If $t\ge a$, convert $\lambda$ to $\nu$ and then to $\gamma$. If $t<a$, use $\nu$ in the same operation and apply fidelity monotonicity. The upper bound by the Bures angle in Section~\ref{sec:fixed} gives equality in both cases.
\end{proof}

Completeness holds after summing product effects. When the two groups of vectors overlap, Bob's matrix need not be an isometry or even a contraction. This is where the proof leaves the LOCC question open.

\section{When a reply from Bob helps}\label{sec:feedback}
The remaining range for LOCC begins with $d=3$ and a resource $(p,q,q)$ with $1/2<p<1$ and $q=(1-p)/2$. Two channels with similar flagged outputs behave differently under one-way communication. For a related separation in state merging see \cite{ym}.

\paragraph{The paired signs in Theorem~\ref{thm:iff}.}
Take the channel \eqref{eq:extra} constructed with the two weights $(p,1-p)$. With the three weights $(p,q,q)$ it has an exact one-way simulator. Write $v_u=\ket{\pi_u(1)}$, $w_u=\ket{\pi_u(2)}$. For each shift $u$ and sign $s=\pm1$, set $b_{sz}=(1+sz\sqrt p)/2$. The matrix with rows
\[
 \sqrt{p/2}\bra{v_u}+s\sqrt{p}\bra0/2,\qquad
 \sqrt{(1-p)/2}\bra{w_u},\qquad \sqrt{1-p}\bra0/2 .
\]
has Gram matrix $\sum_z b_{sz}K_{u,z}^\dagger K_{u,z}$. Summing the first row effects over $u,s$ gives $pI$. Interchanging the other two rows in equally weighted copies gives $qI$ per row. The Fourier measurement of Section~\ref{sec:fixed} therefore delivers these matrices to Bob with the classical labels, after he undoes the permutation. Since the Gram matrices match, Bob can isometrically map each matrix output to the stack of $\sqrt{b_{sz}}K_{u,z}$ over $z$. Discarding the stack label recovers the target since $\sum_s b_{sz}=1$. Bob can resolve the sign after receiving the compressed state.

\begin{prop}[A qutrit separation]\label{prop:trine}
For every $1/2<p<1$, some qutrit-input channel admits exact LOCC simulation from $(p,q,q)$ with one bit from Bob to Alice and free forward communication, but its optimal one-way score is strictly below one.
\end{prop}

\begin{proof}
On the plane perpendicular to $\ket0$ take three real unit vectors $v_j$ at angles $2\pi j/3$, $j=0,1,2$. Choose a perpendicular unit vector $w_j$ in that plane for each. Use orthogonal output flags with
\begin{equation}\label{eq:trine}
 K_j=\ket{j,1}\big(\bra0/\sqrt3+\sqrt{2p/3}\bra{v_j}\big)
       +\ket{j,2}\sqrt{2(1-p)/3}\bra{w_j}.
\end{equation}
The $v_j$ sum to zero and their projectors sum to $3\Pi/2$, where $\Pi$ projects onto the plane. Thus the first row effects sum to $H=\op0+p\Pi$ and the remaining effects sum to $I-H$.

\emph{A protocol with feedback.}
Write the two rows of each $K_j$ as $x_j,y_j$. Alice uses three maps into mutually orthogonal subspaces of her laboratory,
\[
 C_1=\sqrt p\,I,\qquad C_2=\sqrt{I-H},\qquad C_3=\sqrt{H-pI},
\]
where the isometric embeddings into those subspaces are implicit. For each permutation $\pi$ fixing $1$ and either fixing or swapping $2,3$, Alice uses the Kraus map
\[
 \frac1{\sqrt2}\sum_{i=1}^3
     \frac{C_{\pi(i)}\otimes\bra i}{\sqrt{\lambda_i}},
 \qquad \lambda=(p,q,q) .
\]
The two maps are complete by orthogonality and $C_2^\dagger C_2+C_3^\dagger C_3=2qI$. Alice sends $\pi$ to Bob, who relabels accordingly. Up to the outcome factor the joint map is $\sum_i C_i\otimes\ket i$.

Bob measures with Kraus operators
\[
 B_\pm=\big(\ket1\bra1+\ket2\bra2\pm\ket1\bra3\big)/\sqrt2
\]
and sends the sign. Alice corrects it on the third subspace. Her two remaining maps $C_1+C_3$ and $C_2$ have orthogonal ranges and Gram matrices $H$ and $I-H$. By an isometry on those ranges she can therefore replace them by $\sum_j\ket{j,1}x_j$ and $\sum_j\ket{j,2}y_j$. Measuring in the basis $(\ket{j,1}\pm\ket{j,2})/\sqrt2$ and sending the label and sign lets Bob correct the phase and attach the flag. This realizes \eqref{eq:trine}.

\emph{Why one-way communication fails.}
Refine Alice's measurement into bras with rows $a_{\ell i}$ on the input, indexed by resource label $i$. Alice's messages can be combined and Bob's operations deferred until her last message. Bob then receives a map with effect $E_\ell=\sum_i\lambda_i a_{\ell i}^\dagger a_{\ell i}$. Put $A_\ell=p\,a_{\ell1}^\dagger a_{\ell1}$. We have $A_\ell\preceq E_\ell$, $\rank A_\ell\le1$ and $\sum_\ell A_\ell=pI$.

For an exact protocol, dephasing the flags and using their rank-one Choi blocks gives $E_\ell=\sum_j t_{\ell j}K_j^\dagger K_j$ with $t_{\ell j}\ge0$ and $\sum_\ell t_{\ell j}=1$ for each $j$. Consequently
\[
 2p=\sum_\ell\tr(\Pi A_\ell)
 \le\sum_\ell\lambda_{\max}(\Pi E_\ell\Pi)
 \le\sum_{\ell,j} t_{\ell j}\,2p/3=2p .
\]
Equality in the last inequality requires a common top eigenvector for every term with positive weight at each $\ell$. The three top lines are distinct since $p>1/2$. Thus every nonzero $E_\ell$ uses just one $j$.

Equality in the first inequality now gives $(E_\ell-A_\ell)v_j=0$ by positivity. A positive rank-one $A_\ell$ is determined by $A_\ell v_j$ when $\langle v_j,A_\ell v_j\rangle>0$. It must be $t_{\ell j} x_j^\dagger x_j$. Summing gives $H$, contradicting $\sum_\ell A_\ell=pI$ on $\ket0$.

Finally the one-way set is compact. Pair a trace-one measurement effect with the Choi contribution obtained using a conditional Bob channel. These pairs form a compact set. In its convex hull fix the first coordinate to $I/9$ and rescale the second by nine, the input dimension at Alice. This gives exactly the one-way set by finite convex decomposition. Hence a sequence of one-way simulators cannot approach score one.
\end{proof}

\needspace{8\baselineskip}
\section{Scope and reproducibility}
The fixed-rank identity concerns worst-case squared fidelity and free communication. It leaves the optimization over the Schmidt number cone, which can be difficult. At fixed $d$, Theorems~\ref{thm:dim} and~\ref{thm:sep} leave only two-level lists $p>q>0$ with $p>1/(d-1)$ and channels with $S_h>h/(d-1)$ to investigate for LOCC. A counterexample there would separate LOCC from separable operations. The separate, unpublished note \emph{A qutrit obstruction to approximate LOCC simulation} (January 2, 2027) studies a modification of \eqref{eq:trine} for rank-three resources. All results here are independent of that argument.

The accompanying programs check examples of the constructions, the erasure costs and the estimates in Appendix~\ref{app:gap}. The file \texttt{anc/README.md} describes their scope.

\paragraph{Contribution and use of AI.}
Ryan Werner Bastek initiated and directed the investigation. OpenAI's ChatGPT developed the mathematical formulations, constructions, proofs and verification programs, conducted literature searches and prepared the manuscript. Anthropic's Claude reviewed earlier drafts, checked proofs and numerical examples, and suggested references, coherent sign flags and expository changes. The proofs and priority have not been independently verified by a human reviewer.

\appendix
\section{Proof of Proposition~\ref{prop:gap}}\label{app:gap}

\paragraph{Two overlaps.}
Dephase the simulator's output flags, which can only increase fidelity. Write its refined matrices as in Lemma~\ref{lem:split}. Within flag $f$ the target state has a single subnormalized vector, so its root overlap with the comparison block is the Euclidean norm of the list $\tr(\rho_x K_f^\dagger M_\ell)$ in that block. Align a unit vector of coefficients $c_\ell$ with that list, padding with zero operators if needed. For $Y_\ell=c_\ell K_{f(\ell)}$ we have $\sum_{\ell:f(\ell)=f}|c_\ell|^2=1$ and the dephased root fidelity is $F_x=xA+(1-x)B$, where
\[
 A=\frac1r\operatorname{Re}\sum_\ell\tr(\Pi Y_\ell^\dagger M_\ell\Pi),
 \qquad B=\operatorname{Re}\sum_\ell\ip{Y_\ell\ket0}{M_\ell\ket0}.
\]
The two Kraus families are trace preserving, so $|A|,|B|\le1$ and $F_x^2\le xA^2+(1-x)B^2$.

Fix $h$, abbreviate $\tau=\tau_h$ and use $U_\ell,W_\ell$ from \eqref{eq:budgets}. In the $r$ rows of flag $f(\ell)$ write $e_1$ for the first basis vector. Choose rank-$(r-h)$ orthogonal projections $R_\ell,Q_\ell$ with $R_\ell W_\ell=W_\ell$ and $Q_\ell U_\ell=0$. The rank bounds permit both choices, even on zero branches. Set
\[
 z_\ell=\|R_\ell e_1\|^2,\qquad
 z=\sum_\ell\frac{|c_\ell|^2}{2r}z_\ell=\sum_\ell\|R_\ell Y_\ell\ket0\|^2,\qquad
 s=\sum_\ell\|R_\ell M_\ell\ket0\|^2 .
\]
By \eqref{eq:budgets}, $\tau=\sum_\ell\ip{W_\ell\ket0}{R_\ell M_\ell\ket0}\le\sqrt{\tau s}$, so $s\ge\tau$. Splitting along $R_\ell$ and its complement yields
\begin{equation}\label{eq:splitB}
 |B|\le\sqrt{zs}+\sqrt{(1-z)(1-s)},\qquad
 1-B^2\ge(\sqrt\tau-\sqrt z)_+^2 .
\end{equation}
Indeed, if $z<\tau$, then $\sqrt{s(1-z)}-\sqrt{z(1-s)}\ge\sqrt{s}-\sqrt z$ by rationalizing the difference. Here $y_+=\max(y,0)$.

\paragraph{A bound on the plane.}
Let $D=\diag(\lambda_1,\ldots,\lambda_r)$, $\delta=\lambda_1-\lambda_{h+1}$ and $\xi=\delta\lambda_r/(\delta+\lambda_r)$. Assume $\delta>0$, since otherwise the bound at this cut is zero. Put $\alpha=\xi/3$ and $\beta=\alpha/(1+\alpha)$. In one branch omit $\ell$ and write $Y,M,U,W$ for the restrictions to the plane. For real $u$, using $QM=QW$ gives
\begin{align*}
 \|Y-uM\|_F^2+\alpha\|uW\|_F^2
 &\ge\|QY-uQW\|_F^2+\alpha\|uW\|_F^2\\
 &=\beta\|QY\|_F^2+(1+\alpha)\|uQW-QY/(1+\alpha)\|_F^2
       +\alpha\|u(I-Q)W\|_F^2\\
 &\ge\beta\left(\|QY\|_F^2+\frac{\|(I-R)QY\|_F^2}{1+\alpha}\right).
\end{align*}
For the last step the two square terms dominate $\alpha\|uW-QY/(1+\alpha)\|_F^2$, and $(I-R)W=0$.

Write $\omega=\|Qe_1\|^2$. Since $\tr Q=r-h$, subtracting $\lambda_{h+1}I$ from $D$ shows $\tr(QD)\ge\tau+\delta \omega$. In fact each nonnegative head contribution can be dropped except the first, and each nonpositive tail contribution is bounded below by its full value. Also
\[
 \|(I-R)Q\sqrt D\|_F^2\ge\lambda_r\|(I-R)Q\|_F^2
 =\lambda_r\|R(I-Q)\|_F^2
 \ge\lambda_r(\sqrt{z_\ell}-\sqrt \omega)_+^2 ,
\]
where equality uses equal ranks. As $YY^\dagger=|c_\ell|^2 D/2$, minimizing $\delta \omega+\lambda_r(\sqrt{z_\ell}-\sqrt \omega)_+^2/(1+\alpha)$ over $\omega\ge0$ bounds the preceding branch expression below by
\[
 \frac{|c_\ell|^2}{2}\,\beta(\tau+\kappa z_\ell),\qquad
 \kappa =\frac{\delta\lambda_r}{(1+\alpha)\delta+\lambda_r}
 \ \ge\ \frac{\xi}{1+\alpha}.
\]
Sum over branches, divide by $r$, and use \eqref{eq:budgets}. The left side becomes $1-2uA+(1+\alpha\tau)u^2$. Minimizing in $u$ gives
\[
 1-\frac{A^2}{1+\alpha\tau}\ge\beta(\tau+\kappa z),
 \qquad 1-A^2\ge\beta(\kappa z-\alpha\tau).
\]

\paragraph{Combining the bounds.}
By \eqref{eq:splitB}, $\sqrt\tau\le\sqrt z+\sqrt{1-B^2}$. Weighted Cauchy--Schwarz gives $z\ge(12/13)\tau-12(1-B^2)$. Since $\xi\le(\delta+\lambda_r)/4\le1/4$, we have $\beta \kappa \le(\xi/3)\xi\le1/48$, $\beta\ge4\xi/13$ and $\kappa \ge12\xi/13$. Thus
\begin{align*}
 1-F_{4/5}^2
 &\ge \tfrac45\beta\big((12\kappa /13-\alpha)\tau\big)
      +\tfrac15(1-48\beta \kappa )(1-B^2)\\
 &\ge \tfrac{16}{65}\big(\tfrac{144}{169}-\tfrac13\big)\tau \xi^2
 \ \ge\ \tau \xi^2/8 .
\end{align*}
The same input works for each cut, proving \eqref{eq:floor}.

\paragraph{A sharper estimate for two weights.}
Take $\lambda=(2/3,1/3)$, $h=1$ and $\tau=1/3$. For $z\le\tau$ the right side of the first inequality in \eqref{eq:splitB} is largest at $s=\tau$. Square it and use
$2\sqrt{2z(1-z)/9}\le(5/17)(1-z)+(34/45)z$. At $z=1/3$ the resulting line equals $2303/2295$ and is increasing. Thus for all $z$,
\begin{equation}\label{eq:B}
 B^2\le49/51+(98/765)z .
\end{equation}

For the plane estimate take real $u$. In each branch put $Y=Y_\ell\Pi$, $M=M_\ell\Pi$, $W=W_\ell\Pi$ and $R=R_\ell$. Then
\begin{align*}
 \|Y-uM\|_F^2+\tfrac19\|uW\|_F^2
 &\ge\min_{\rank U'\le1,\ RW'=W'}\big(\|Y-U'-W'\|_F^2+\tfrac19\|W'\|_F^2\big)\\
 &=\min_{\rank U'\le1}\|(I-\tfrac9{10}R)^{1/2}(Y-U')\|_F^2
   =\tfrac{|c_\ell|^2}{2}\,g(z_\ell).
\end{align*}
The first equality completes a square in $W'$. The second takes the smaller squared singular value after left weighting. Since $YY^\dagger=(|c_\ell|^2/2)\diag(2/3,1/3)$, $g(z)$ is the smaller root of
\[
 y^2-(7/10-3z/10)y+1/45=0 .
\]
Writing $T_z=7/10-3z/10$, we have $g^{\prime\prime}(z)=2(3/10)^2/[45(T_z^2-4/45)^{3/2}]>0$ on $[0,1]$. Sum over branches, divide by two, use Jensen's inequality and minimize the left side $1-2uA+(28/27)u^2$ in $u$. Thus
\begin{equation}\label{eq:A}
 A^2\le(28/27)(1-g(z))\le5698/5679-(14/631)z .
\end{equation}
The upper affine bound is the tangent at $z=98/351$, where $g=1/26$ and $g^\prime=27/1262$. Combining \eqref{eq:B} and \eqref{eq:A} in $F_x^2\le xA^2+(1-x)B^2$ cancels $z$ for $x=4417/5182$ and gives $1-F_x^2\ge137/46638$.\hfill$\square$

\end{document}